\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,xcolor,hyperref}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A sharp covariance bound from a single matroid basis exchange},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\ww}{\operatorname{wt}}
\title[Covariance and basis exchange]{A sharp covariance bound from a single\\ matroid basis exchange}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Choose a random basis of a finite matroid with probability proportional to the
product of its element weights. For any two distinct elements, the absolute
covariance of their inclusion indicators is at most one quarter of the
probability that they can be exchanged in the sampled basis. The constant
is sharp. A stronger bound uses the geometric mean of the two directed
exchange probabilities. We prove a two-sided inequality for weighted basis
counts by composing marked matroids in series. With a suitable rescaling,
the difference of two geometric means and the mass of common completions
both multiply under composition.
\end{abstract}
\maketitle

\section{The bound}
A single basis exchange is a local operation. Its availability in a random
basis controls how strongly the two elements can depend on one another,
even when their correlation is positive.

Let $M$ be a finite matroid with nonnegative element weights $\lambda_g$.
Write $\ww(A)=\prod_{g\in A}\lambda_g$ and let $B$ be a random basis with
$\prob(B=A)=\ww(A)/Z$ for each basis $A$, where the sum $Z$ of all basis
weights is positive. For distinct $e,f$ put $X_e=\one_{\{e\in B\}}$ and
define the directed exchange event
\[
 E_{ef}=\{e\in B,\ f\notin B,\ (B\setminus\{e\})\cup\{f\}
           \text{ is a basis}\}.
\]

\begin{theorem}\label{main}
For every such weighted matroid and pair of elements,
\begin{equation}\label{cov}
 \left|\cov(X_e,X_f)\right|
 \le \frac12\sqrt{\prob(E_{ef})\prob(E_{fe})}
 \le \frac14\prob(E_{ef}\cup E_{fe}).
\end{equation}
Both constants are best possible.
\end{theorem}

For the uniform rank-one matroid $U_{1,2}$ on $\{e,f\}$ with equal positive weights,
the covariance is $-1/4$ and the two directed exchange probabilities
are each $1/2$. Thus equality holds throughout. At the other extreme,
if either directed probability vanishes, the theorem implies independence
of the two indicators.

The correlation constants studied by Huh, Schr\"oter and Wang \cite{HSW}
compare products of the four marked basis counts. Here the additional
quantity is the weight of the sets that admit either element as a
completion. We use a one-sided consequence of the exchange inequality
in \cite{M}. For the reverse direction we build on the multiplication of
Rayleigh differences under 2-sums in the proof of \cite[Theorem 3.5]{CW}.
The extra step is to arrange exact multiplication for a difference of
square roots. A fixed example of positive correlation then converts
any violation on the negative side into a violation on the positive side.

\section{Stripped counts}
Give the two marks $e,f$ weight one for now. Among subsets $A$ of the
remaining ground set define
\[
 \PP=\{A:A\cup\{e\}\text{ is a basis}\},\qquad
 \QQ=\{A:A\cup\{f\}\text{ is a basis}\}.
\]
Write $p,q,w$ for the total weights of $\PP,\QQ,\PP\cap\QQ$ respectively.
Let $s$ be the total weight of bases avoiding both marks, and $i$ the
sum of $\ww(A)$ over unmarked sets $A$ for which $A\cup\{e,f\}$ is a
basis. Set
\[
 x=\sqrt{pq},\qquad t=\sqrt{is},\qquad \delta=x-t .
\]

\begin{theorem}\label{root}
For every finite matroid with two distinct marks and arbitrary nonnegative
weights on its unmarked elements,
\begin{equation}\label{rootineq}
 \boxed{\left|\sqrt{pq}-\sqrt{is}\right|\le w.}
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{root}]
Restore the marked weights $a=\lambda_e$ and $b=\lambda_f$.
Then $Z=s+ap+bq+abi$. Direct expansion gives
\[
 \cov(X_e,X_f)=\frac{ab(is-pq)}{Z^2},\qquad
 \prob(E_{ef})=\frac{aw}{Z},\qquad
 \prob(E_{fe})=\frac{bw}{Z}.
\]
Theorem~\ref{root} gives $|is-pq|\le (x+t)w$. Since
$Z\ge 2\sqrt{ab}(x+t)$ by two applications of the arithmetic--geometric
mean inequality, the first bound in \eqref{cov} follows. The second
uses the same mean inequality and disjointness of the events.
\end{proof}

For positive $s,p,q,i$, the choice
$a=\sqrt{sq/(ip)}$, $b=\sqrt{sp/(iq)}$ makes $ap=bq$ and $abi=s$.
This gives equality in the estimate of $Z$, so the first bound in
\eqref{cov} for all marked weights also implies \eqref{rootineq}.
A consequence without radicals is
\begin{equation}\label{exclusive}
                 (p-w)(q-w)\le is.
\end{equation}
Indeed $x\ge w$ and $(x-w)^2-(p-w)(q-w)=w(p+q-2x)\ge0$.

\section{The one-sided estimate}
It suffices to prove Theorem~\ref{root} for positive unmarked weights,
since all five counts are polynomials in them. We first dispose of zero
cells. If $is>0$, exchanging either mark out of a basis containing both
towards one avoiding both gives $pq>0$. If $is=pq=0$ the claim is
immediate. If $is=0<pq$, then $\PP=\QQ$. Indeed, suppose
$A\in\PP\setminus\QQ$ and $C\in\QQ$. Exchange $e$ out of $A\cup\{e\}$
towards $C\cup\{f\}$. Its replacement cannot be $f$, so $s>0$.
By the insertion form of basis exchange, insert $f$ into $A\cup\{e\}$
while deleting an element outside $C\cup\{f\}$. This element cannot
be $e$, so $i>0$, a contradiction. Interchanging the marks gives
the other inclusion. Thus $p=q=w$ in this case.

Assume henceforth that $s,p,q,i>0$. The overlap $w$ can still vanish.

\begin{lemma}\label{one}
We have $t-x\le w$.
\end{lemma}
\begin{proof}
Set $u=q-w$ and $v=p-w$. The weighted form of
\cite[Sections 3--4, equation (4)]{M} with $k=\infty$ says
\[
             \frac{u}{t+u}+\frac{v}{t+v}+\frac{w}{t}\ge1.
\]
Here $q$ is the quantity denoted $b$ in that paper. Parallel copies of unmarked
elements realize integral weights with the same multiplicities on
common completions. Homogeneity and continuity extend the inequality
to all positive weights. Multiplying by
$t(t+u)(t+v)$ gives
\[
             t^3\le uvt+w(t+u)(t+v).
\]
Suppose $t>x$, since otherwise the conclusion is immediate. Then
$uv\le x^2<t^2$. Using $x^2=(u+w)(v+w)$ gives
\[
 t^2-x^2\le w(t-w+uv/t)\le w(2t-w).
\]
Thus $(t-w)^2\le x^2$, as required.
\end{proof}

\section{Composition with two surviving marks}
Let $A$ and $B$ be two marked matroids on disjoint ground sets, each
with positive entries in the matrix
\[
                  F=\begin{pmatrix}s&q\\p&i\end{pmatrix}.
\]
Rows indicate presence of the first mark and columns presence of the
second. Join the second mark of $A$ to the first mark of $B$ by a
matroid 2-sum, and call the result $C=A\circ B$. The joining marks
are neither loops nor coloops. The other marks become the first and
second marks of $C$ in order.

\begin{lemma}\label{join}
With weights inherited on the remaining elements,
\begin{equation}\label{mat}
 F_C=F_A\begin{pmatrix}0&1\\1&0\end{pmatrix}F_B,\qquad
 w_C=w_Aw_B.
\end{equation}
One can rescale the unmarked weights in $B$ by a common positive factor
so that, using the resulting counts,
\begin{equation}\label{mul}
                         \delta_C=\delta_A\delta_B.
\end{equation}
Under this rescaling $\delta_B$ and $w_B$ are multiplied by the same
positive factor.
\end{lemma}
\begin{proof}
A basis of $C$ is obtained from local bases using exactly one joining
mark, with that mark then deleted. The sizes on the two sides determine
which joining mark was used, so each resulting basis is counted once.
This gives the matrix product. For a common completion in $C$, strip
both surviving marks. On side $A$ the remaining number of elements is
either $r_A-1$ or $r_A-2$ if the first mark was used, and either
$r_A$ or $r_A-1$ if it was absent, where $r_A$ is the rank. Thus it
must be $r_A-1$, and similarly $r_B-1$ on side $B$. On each side the
stripped set must therefore admit either local mark. Conversely any
two local common completions work together. This proves the second
identity in \eqref{mat}.

Put $U=i_As_Bq_Aq_B$ and $V=s_Ai_Bp_Ap_B$. Multiplication gives
\begin{align*}
 x_C^2&=x_A^2x_B^2+t_A^2t_B^2+U+V,\\
 t_C^2&=x_A^2t_B^2+t_A^2x_B^2+U+V.
\end{align*}
Since $\sqrt{UV}=x_Ax_Bt_At_B$, equality $U=V$ yields
$x_C=x_Ax_B+t_At_B$ and $t_C=x_At_B+t_Ax_B$. Subtraction gives
\eqref{mul}. Scaling all unmarked weights of $B$ by $\lambda>0$
multiplies $s_B,p_B,q_B,i_B,w_B$ by powers of $\lambda$ with exponents
$r_B,r_B-1,r_B-1,r_B-2,r_B-1$, respectively. Hence $U/V$ is multiplied
by $\lambda^2$, while $\delta_B$ and $w_B$ both scale by
$\lambda^{r_B-1}$. Taking $\lambda=\sqrt{V/U}$ using the original
values enforces $U=V$.
\end{proof}

\section{Amplification}
\begin{proof}[Proof of Theorem~\ref{root}]
By Lemma~\ref{one} it remains to exclude a marked matroid $A$ with
$\delta_A>w_A$. We need one fixed marked matroid $D$ with all four
cells positive and $\delta_D<0$. For concreteness use the Divoux--Wang
construction \cite{DW} as counted in \cite[Section 5]{M}. Start from
two disjoint copies of the uniform matroid $U_{4,8}$, freely extend
their direct sum by $e$ and then freely coextend by $f$. With unit
weights, $H=\binom84$ and $J=\binom83$ give
\[
 (s_D,p_D,q_D,i_D)=(2HJ,H^2+2J^2,H^2,2HJ),\qquad
                    \frac{i_Ds_D}{p_Dq_D}=\frac{64}{57}>1.
\]
In particular $w_D>0$ by Lemma~\ref{one}.

If $w_A=0$, use Lemma~\ref{join} to join $A$ to a rescaled $D$.
The result has zero overlap and strictly negative $\delta$, contradicting
Lemma~\ref{one}. Otherwise write $\phi=\delta/w$ for objects with
positive overlap. This quantity is unchanged by the rescaling in
Lemma~\ref{join}. Compose $n$ copies of $A$ and then $D$, rescaling
each new factor at the time it is appended. All four entries stay
positive by \eqref{mat}. The resulting ratio is
\[
                        \phi_A^n\phi_D.
\]
Since $\phi_A>1$ and $\phi_D<0$, this is eventually less than $-1$,
again contradicting Lemma~\ref{one}. This proves the result for
positive weights. Continuity gives the full statement.
\end{proof}

\section*{Verification and scope}
The accompanying Lean 4 development proves the square-root inequality
for actual marked masses and both bounds in Theorem~\ref{main}.
It derives the one-sided estimate from the signed exchange argument
and constructs the 2-sum by basis exchange. In place of the rescaling
argument, the formal proof joins a matroid to its reversal and repeatedly
doubles the result before composing with the fixed positive example.
The balancing formula in Lemma~\ref{join}, the consequence
\eqref{exclusive}, and the two-element sharpness check are written
arguments. The bound here leaves the optimal universal odds ratio open.

We used the mathematical records of the NSF Institute for Computer-Aided
Reasoning in Mathematics (ICARM), NSF DMS 2425401.

OpenAI Codex contributed extensively to mathematical research,
formalization, computation and writing. This preprint is primarily
AI-generated and has not undergone human review.

\end{document}